\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{1C5584}
\definecolor{accent}{HTML}{854051}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{EBF3FA}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Structural Complexity of Mathematical Methods: When Does Sharing a Lemma Change the Cost?},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v1.152},
pdfkeywords={Proof complexity, polynomial calculus, method bases, clause exchange, additive bases},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/scmm.html?edition=r000001-587b33a0eca2}
\newcommand{\ed}{https://liyc-math.github.io/scmm/v1-152}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\bk}[2]{\href{\ed/monograph.pdf\#page=#1}{#2}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}

\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.26}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Structural Complexity of Mathematical Methods: When Does Sharing a Lemma Change the Cost?}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Title and abstract}{start}\hypertarget{sec-start}{}\label{p-start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Structural Complexity of\\Mathematical Methods\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}When Does Sharing a Lemma Change the Cost?\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
If two proof methods succeed together but neither suffices alone, must they exchange intermediate conclusions? We compare polynomial calculus with resolution over different prime fields under four rules for choosing a verifier and sharing clauses. On a family of bounded-width formulas with $\Theta(n)$ variables, every adaptive case tree using characteristics two and three costs $2^{\Omega(n)}$, whereas an exchange of certified clauses has polynomial cost. We describe which sets of methods can succeed under each rule and how a bound on communication rounds changes the answer. A four-clause example makes the accounting explicit. We then examine the additional information needed to find a short proof when only its existence is promised.
\end{abstract}

\sub{One bit in common}
Consider the conjunction of the four clauses below. The bit $x$ occurs only in the left pair and $y$ only in the right. Only $z$ occurs on both sides. Both verifiers see the entire input.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\node[fill=wash,minimum width=4cm,minimum height=1.25cm,align=center] (left) at (-3.6,0) {$z\vee x$\\$z\vee\neg x$};
\node[fill=wash,minimum width=4cm,minimum height=1.25cm,align=center] (right) at (3.6,0) {$\neg z\vee y$\\$\neg z\vee\neg y$};
\draw[->,blue,thick] (left.east) -- node[above,ink] {$z$} node[below,font=\small\sffamily,blue] {certified clause} (right.west);
\node[below=4pt,font=\small\sffamily,text=slate] at (left.south) {Forces $z=1$};
\node[below=4pt,font=\small\sffamily,text=slate] at (right.south) {Forces $z=0$};
\end{tikzpicture}
\end{center}

A case tree asks for the value of $z$. Each answer leaves a contradictory pair of units. A prover can also certify $z$ from the left pair and send it to a second verifier, who uses the right pair to finish.

\key{What does it cost to justify the arrow? On \atp{four} we charge every line of both certificates, including the lines that establish the message.}

{\smalltype\color{slate}\textbf{Keywords}\enspace Proof complexity, polynomial calculus, method bases, finite groups, additive bases.\par
\textbf{Mathematics Subject Classification (2020)}\enspace Primary 03F20. Secondary 68Q17, 68Q15.\par}

\foot{\textbf{Scope}\enspace Selected results from the nine volumes of \href{\site}{web edition w001} \cite{Book}. See the \pg{map}{reading paths} and \pg{atlas}{source guide}.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{What can one method tell another?}{01\quad RESEARCH PROGRAM}
A contradiction may be easy to see after adding equations modulo two. A verifier working modulo three can read the same Boolean clauses, yet adding its equations may give no contradiction. Which part of a proof can cross that boundary? We let a verifier send a clause after establishing its Boolean meaning in its own field.

\sub{The local calculus}
Polynomial calculus with resolution (PCR) uses two formal variables $x,\bar x$ for each Boolean bit. Its Boolean axioms are
\[
          x^2-x=0,\qquad \bar x^2-\bar x=0,\qquad x+\bar x-1=0.
\]
The false indicator of the literal $x$ is $\bar x$, and that of $\neg x$ is $x$. Encode a clause by setting the product of its false indicators equal to zero. In particular $z\vee\neg x$ gives $\bar z x=0$. The empty product is $1$.

A proof takes linear combinations over the chosen field and multiplies an earlier line by one formal variable at a time. We write just the left side of each equation. Deriving $1$ proves inconsistency, since it asserts $1=0$. Products are expanded and like terms collected.

\sub{Reading paths}
\begingroup\smalltab\renewcommand{\arraystretch}{1.39}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.255\linewidth}YY@{}}
\toprule
\textbf{Question}&\textbf{First calculation}&\textbf{Where it leads}\\\midrule
\pg{four}{When does sharing help?}&Four clauses and four protocols, pp.~\pg{four}{3}--\pg{separate}{5}&Common clause tests and paired laws, pp.~\pg{flow}{6}--\pg{laws}{8}\\
\pg{rounds}{What can we learn in time?}&Batches and paths, pp.~\pg{rounds}{9}--\pg{path}{10}&Reconstruction and verification, pp.~\pg{observe}{11}--\pg{verify}{12}\\
\pg{character}{Which fields suffice?}&Characters and cosets, pp.~\pg{character}{13}--\pg{language}{14}&Sparse dictionaries, method bases and cochains, pp.~\pg{dictionary}{15}--\pg{boundary}{17}\\
\pg{gates}{What must a calculation retain?}&Cancellation and shared rows, pp.~\pg{gates}{18}--\pg{mask}{19}&Covering a group and counting representations, pp.~\pg{coverage}{20}--\pg{counts}{21}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{A message has a sender}
To publish $C$, the sender refutes the input and earlier publications under the units that falsify $C$. The recipient may then write the clause polynomial over its own field. The sender's intermediate equations remain local.

\foot{\textbf{Scope}\enspace Numbered statements and open questions refer to \cite{Book}. See \bk{14}{\S2.1} for the calculus and \bk{16}{Definition 2.1} for the protocols. The opening example and its line counts are worked out here.}

\head{four}{How much does the arrow cost?}{02\quad FOUR CLAUSES}
Charge a written line with $u$ nonzero monomials $1+u$, including an axiom or a premise. Reuse within a certificate is free. We use binary linear combinations and display each polynomial without its right side zero.

\sub{One field proves both units}
Put $L=\bar z\bar x+\bar z x$. The first pair forces the unit $z$, encoded by $\bar z$. Here are all six lines of a derivation.
\[
\begin{array}{rllr}
 &\text{polynomial}&\text{reason}&\text{cost}\\\hline
1&\bar z\bar x&z\vee x&2\\
2&\bar z x&z\vee\neg x&2\\
3&L&1+2&3\\
4&x+\bar x-1&\text{complement axiom}&4\\
5&\bar z x+\bar z\bar x-\bar z&\bar z\text{ times line }4&4\\
6&\bar z&3-5&2
\end{array}
\]
The cost is $17$. Replacing $\bar z$ by $z$ and the pair $(x,\bar x)$ by $(y,\bar y)$ gives $z$ from the right pair for another $17$. Write the complement axiom for $z$, add the units and subtract the axiom. This costs $4+3+2$, giving $43$ in all.

\sub{A split or a publication}
Query $z$. The branch $z=0$ leaves $x,\bar x$ and the branch $z=1$ leaves $y,\bar y$ as contradictory unit polynomials. Each leaf costs $2+2+4+3+2=13$. Pay for the root and two leaves as well.

To publish $z$, derive $\bar z$ as above, write the falsifying assumption $z$ and finish with the same three lines as in the direct proof. The recipient derives $z$ from the right pair and reads $\bar z$ from the publication. Each certificate costs $17+2+4+3+2=28$. Publishing a clause costs one plus its length.
\key{\[
 \text{Split}\quad 3+2\cdot13=29,\qquad
 \text{Exchange}\quad 28+2+28+1=59.
\]
The last unit pays for the empty clause. Thus the split costs $29$, the direct proof $43$ and the exchange $59$. These are upper bounds from three explicit proofs. Their order can change on a growing family.}

\foot{\textbf{Volume I}\enspace \bk{15}{Line charges}, \bk{16}{global costs} and the \bk{17}{two-clause certificate}. The derivations work in every characteristic. Either verifier could also handle the entire input alone.}

\head{protocols}{What is a method basis?}{03\quad FOUR PROOF PROTOCOLS}
Fix a list of distinct primes. For each $p$ the method is PCR over $\mathbb F_p$. A set $S$ makes its fields available throughout the proof. For an unsatisfiable formula $F$ in conjunctive normal form write $C(F;S)$ for the minimum total cost under a specified protocol. An empty method set has infinite cost.

\sub{Where the choice of field is made}
\begingroup\smalltab\renewcommand{\arraystretch}{1.46}
\begin{tabularx}{\linewidth}{@{}lYY@{}}
\toprule
\textbf{Cost}&\textbf{Allowed choice}&\textbf{What is charged}\\\midrule
$C_{\rm ind}$&One field for the entire input&One refutation\\
$C_{\rm case}$&Query input bits in a binary tree. Choose a field per leaf.&All tree nodes and all leaf refutations of restricted inputs\\
$C_{\rm int}$&Choose a sender for each successive clause, ending with the empty clause.&All certificates and one plus the length of each publication\\
$C_{\rm hyb}$&Combine queries with local exchanges. Use messages from ancestors on the current path.&Tree nodes, certificates, exported lengths and terminal refutations\\
\bottomrule
\end{tabularx}\par\endgroup

To certify $D$, refute the input with the available earlier clauses and units falsifying $D$. A sibling branch supplies no premise. Only original variables may be queried or used in public clauses. Unrestricted exchange allows any clause width and any number of publications, with all costs retained. A one-node tree pays for its root. A flat sequence publishing only the empty clause pays one extra unit. Thus
\[
 C_{\rm hyb}\le C_{\rm case}\le1+C_{\rm ind},\qquad
 C_{\rm hyb}\le C_{\rm int}\le1+C_{\rm ind}.
\]

To check soundness, follow a hypothetical satisfying assignment through the tree. At the first publication it falsifies, the assignment satisfies all earlier premises and every falsifying unit. This contradicts the sender's certificate. If every publication holds, the terminal refutation excludes the assignment.

\sub{A fixed choice for a growing family}
For $\mathcal F=(F_n)$ define
\[
 \mathcal F_C=\{S:C(F_n;S)\le n^a\text{ eventually for some }a\},\qquad
 \mathcal B_C=\min_{\subseteq}\mathcal F_C.
\]
Every superset of a successful choice succeeds. The inclusion-minimal successful sets are the method bases. They may differ in cardinality. The set $S$ and exponent stay fixed, though even the field chosen for an individual refutation may vary with $n$.

\foot{\textbf{Volume I}\enspace \bk{16}{Definition 2.1} and \bk{17}{\S2.3}. A polynomial cost bound imposes no search requirement. On \atp{inverse} we instead measure growth in the written input length.}

\head{separate}{When is exchange indispensable?}{04\quad A GENUINE SEPARATION}
Consider just characteristics two and three. On even indices choose formulas easy only in characteristic two, and on odd indices reverse the roles. Each singleton fails infinitely often. The pair is a method basis even for individual proofs, yet no proof needs a message.

A second example lets the choice depend on an input bit. One value activates a contradiction of the first kind, the other a contradiction of the second. A single split suffices. More generally, \bk{13}{Theorem 1.1} realizes every monotone feasibility law failing on the empty list and succeeding on the full list, simultaneously for pure cases, exchange and hybrids.

\sub{A family with no cheap case tree}
Choose three disjoint bounded-degree expanders, each with $\Theta(n)$ vertices and edge expansion at least four as in \bk{18}{(2)}. On the first, bipartite graph, let $A(X)$ and $B(X)$ encode parity constraints on opposite sides with odd total charge. Each side is satisfiable. On the other graphs take inconsistent flow systems $H_2(Y)$ and $H_3(Z)$ as on \atp{flow}. Form
\[
             F_n=(A(X)\vee H_2(Y))\wedge(B(X)\vee H_3(Z)).
\]
Distribute the disjunctions over clauses. No selector bit is present. A verifier in characteristic two certifies each clause of $A$ by falsifying it, which exposes $H_2$. Characteristic three supplies $B$ in the same manner. Characteristic two finishes by adding the parity equations.

\key{With both fields available, \bk{14}{Theorem 1.2} gives
\[
      C_{\rm case}(F_n)\ge 2^{\Omega(n)},\qquad
      C_{\rm int}(F_n)\le n^{O(1)}.
\]
For every input, \bk{14}{Theorem 1.3} converts unrestricted hybrid proofs to flat proofs with at most quadratic cost.}
The leaf can choose its field after seeing the path. An adversary samples a value when a fresh edge can be removed without disconnecting its component. On a bridge, it keeps the charge defect in the larger part. Expansion leaves both terminal fields expensive until at least $\varepsilon n$ random choices have occurred. If every reachable leaf is that late, its probability is at most $(2/3)^{\varepsilon n}$. The tree must then have exponentially many leaves.

\foot{\textbf{Volume I}\enspace \bk{27}{\S9}, \bk{28}{Lemma 9.1} and \bk{29}{the case lower bound}. This family has $\Theta(n)$ variables and $\Theta(n^2)$ clauses of bounded width. The exponential lower bound uses $n$ as the size parameter.}

\head{flow}{What survives a change of field?}{05\quad A COMMON CLAUSE TEST}
Orient a connected graph. Give edge $e$ a value $u_e\in\mathbb F_p$, represented by $p$ Boolean indicators, exactly one true. At each vertex forbid tuples violating its row of
\[
                   Bu=b,\qquad \sum_v b_v\ne0 ,
\]
where $B$ is the signed incidence matrix. For fixed $p$ and bounded degree, a constant-size truth table gives the linear row in characteristic $p$. Adding rows cancels all edges. What prevents several other characteristics from doing equally well together?

\sub{Leaving one component unchecked}
Let $\beta$ be the minimum cut size separating two vertex sets each containing at least a quarter of the graph. Choose $d$ at least the maximum degree with $2d<\beta$. Removing any $Q$ of at most $d$ edges leaves a component containing over three quarters of the vertices. Otherwise a union of components gives a forbidden cut.

On the edges of $Q$ impose the summed equation of each remaining component except the largest. The resulting table $L(Q)$ is nonempty. Contract the components, balance the charge at the omitted vertex and solve along a spanning tree.
\key{A clause on $Q$ passes the test if it holds throughout $L(Q)$. Every available characteristic different from $p$ reads the same verdict. The empty clause fails. Passing is a property of the clause and the table, so the test remains meaningful when the next certificate uses another field.}

\sub{Why a short certificate respects the test}
For each verifier of characteristic different from $p$, extend scalars to include a primitive $p$th root of unity. Fourier expansion writes indicators as sums of characters. A linear map on terms involving at most $d$ edges identifies characters proportional on the local tables, retaining their scalar ratios. On a fixed $Q$ with $|Q|\le d$, its kernel consists exactly of functions vanishing on $L(Q)$. The kernel is stable under multiplication by one indicator when one level remains.

Multiply each certificate line by the false indicator of its target clause $C$. The falsifying units now vanish. If earlier messages pass and the certificate degree plus $|C|$ is at most $d$, the last line shows that $C$ passes in every field under consideration.

\foot{\textbf{Volume I}\enspace \bk{18}{Lemma 3.1}, \bk{19}{Lemma 4.1}, \bk{20}{Lemma 4.2} and \bk{21}{Theorem 5.1}. On bounded-degree expanders the \bk{22}{degree estimate} yields exponential cost for narrow exchange when no field has characteristic $p$.}

\head{flatten}{Can a clause replace a branch?}{06\quad GUARDS AND RESTRICTIONS}
A tree can choose a verifier after seeing the answers to several queries. To transmit what that verifier learns, record the path $\rho$ by a clause $G_\rho$ false precisely on assignments extending $\rho$. On the path $x=0,\ y=1$, the local conclusion $u\vee v$ becomes
\[
                  x\vee\neg y\vee u\vee v.
\]
Falsifying this longer clause restores the path and the assumptions of the local certificate. The guards of all ancestors are then false, so their publications recover exactly the premises needed for replay.

\sub{Returning from a node}
Traverse the tree in depth-first order. Each leaf publishes its guard. After a query of $z$ the children return $G_\rho\vee z$ and $G_\rho\vee\neg z$. Under the units falsifying $G_\rho$ these contradict each other. The root returns the empty clause.
\key{A hybrid proof of cost $s$ over a fixed nonempty set of fields gives a flat proof of cost $O((1+s)^2)$ without new variables. The clauses may grow wider.}

One detail matters for this estimate. A long input clause costs just one monomial. Among degrees $1,\ldots,s$ some degree is absent across all certificates, since the constant occurs. Discard terms at and above this gap. Formal multiplication by a variable cannot jump it. The surviving restricted clause premises have width below $s$, and restoring the path adds at most $s$ literals. Removing fixed factors by successive prefix products takes linear work per premise.

\sub{Why wide clauses can still be expensive}
In the flow construction, double every edge of a bounded-degree expander. Fix a random copy of each edge to a random value. This preserves the total charge and leaves the original graph. The probability a width-$w$ clause survives is at most $e^{-cw}$ for fixed $p$. A union bound removes all wide messages of a small transcript. The test on \atp{flow} now forces exponential cost even with unrestricted exchange.

\foot{\textbf{Volume I}\enspace \bk{14}{Theorem 1.3}, \bk{25}{proof and Corollary 7.2}. For the random restriction and the unrestricted flat lower bound see \bk{22}{Lemma 6.1} and \bk{24}{Theorem 6.2}.}

\head{laws}{Which pairs of laws can occur?}{07\quad REALIZING TWO LAWS}
Fix a nonempty finite list $P$ of distinct primes. Let $f(S)$ record polynomial feasibility with exchange and $g(S)$ feasibility by pure cases. Require failure for a nonempty set to mean exponential cost at every sufficiently large size. Assume $f(P)=1$.

\key{The attainable pairs consist of monotone functions vanishing at $\varnothing$ with $f(P)=1$ and
\[
            g(S)\le f(S),\qquad g(\{p\})=f(\{p\})\quad(p\in P).
\]
Conversely, one bounded-width, bounded-occurrence family of linear size realizes any such pair.}
The guard construction gives the inequality. Within one field, multiplying by the target's false indicator discharges its assumptions. The verifier can retain the resulting clause polynomial and replay the whole sequence internally.

\sub{A construction from two independent blocks}
Write $i_f(S)=1$ if $S$ contains a successful singleton of $f$. The first block requires genuine communication for every success beyond $i_f$. In the second block, only a bounded number of bits occur in the messages of a successful proof. Query them all. Each message is now true or false. At the first false one its certificate becomes a refutation. If none fails, use the final certificate.
\[
\begin{array}{c|cc}
 \text{block}&\text{exchange}&\text{pure cases}\\\hline
 A&f&i_f\\
 B&g&g\\
 A\wedge B&f\vee g=f&i_f\vee g=g
\end{array}
\]
Omit $B$ if $g$ vanishes identically. A proof can ignore either block. The hard direction is that two failures remain a failure. On disjoint variables, the relevant width and case-rank parameters of the conjunction equal the smaller of the two component values.

When $f(S)>g(S)$, even a hybrid proof of polynomial cost must mention linearly many distinct bits in its messages. Branching on $v$ such bits converts cost $s$ to pure-case cost at most $2^v O(2+s)$.

\foot{\textbf{Volume IV}\enspace \bk{546}{Theorem 74.8}, using \bk{544}{Theorem 74.6} and \bk{545}{Proposition 74.7}. The statement concerns Boolean formulas in conjunctive normal form. See \atp{language} for a fixed constraint language.}

\head{rounds}{How long must a verifier wait?}{08\quad SYNCHRONOUS EXCHANGE}
Within a batch each verifier can continue its own derivations. A different verifier sees the results only after the batch ends. One verifier finishes privately. The last computation therefore adds no batch.

Give each implication a color denoting the field that can use it efficiently. Write $c_i(X)$ for the result of starting at $X$ and applying all rules of color $i$ until no new conclusions appear. For seeds $A$, available colors $S\ne\varnothing$ and forbidden vertices $B$, put
\[
 X_0=A,\qquad X_{j+1}=\bigcup_{i\in S}c_i(X_j),\qquad
 r(S)=\min\{t\ge0:X_{t+1}\cap B\ne\varnothing\}.
\]
A missing arrival means $r(S)=\infty$. Exhausting a single color can take many steps.

\sub{A fork that needs only one publication batch}
Start at $a$, forbid $e$ and use the following rules.
\[
\begin{array}{c|l}
p & a\to b,\quad b\to c\\
q & a\to d\\
s & \{c,d\}\to e\\
q & c\to h\\
p & h\to e
\end{array}
\]
With all colors, $X_1$ contains $c,d$, so $s$ finishes. Without color $s$, the successive new sets are $\{b,c,d\},\{h\},\{e\}$. Two batches suffice and one fails. Each of $p,q$ is indispensable. The extra batch makes $s$ dispensable.

\sub{From implications to Boolean inputs}
The all-public construction realizes this calculation for any fixed finite network reaching a forbidden vertex with all colors. Each vertex stands for a conjunction of many binary clauses. No single input bit names that conjunction. Even clauses mentioning the arithmetic witnesses are allowed. Each finite threshold admits polynomial cost. Any smaller budget forces exponential cost.

\foot{\textbf{Volume II}\enspace \bk{125}{Batch convention}, \bk{126}{equations (72)--(73)}, \bk{234}{Theorem 39.4} and \bk{235}{Theorem 39.5}. With eventual polynomial feasibility alone, alternating the successful field across sizes can \bk{236}{change the zero-batch law}.}

\head{path}{Can a long proof speak only locally?}{09\quad COMMUNICATION ALONG A PATH}
Take a path of $L\ge2$ implications, alternating two distinct prime colors. The initial vertex is a seed and the last forbidden. Give each vertex $m$ pairs of bits. Its assertion requires at least one true bit per pair. The Boolean construction has $N=\Theta(Lm)$ literal occurrences. Use both fields.

\sub{Two requirements on the same branch}
At each interior vertex $j$, let $B_j$ contain its input pairs and the auxiliary input indicators of the two adjacent rules. For a branch $\pi$, let $U_\pi$ collect the distinct input bits appearing in its publications. Suppose $\log(2+N)=o(m)$.

\key{In every polynomial-cost family of trees interleaving bit queries with synchronous exchange, some branch uses at least $L-1$ batches and satisfies
\[
                  |U_\pi\cap B_j|>\varepsilon m\qquad(1\le j<L)
\]
for a fixed $\varepsilon>0$ and all sufficiently large sizes.}
Each bit lies in at most two regions. The branch therefore uses $\Omega(N)$ distinct bits. Sending the $m$ binary clauses at each interior vertex uses exactly $2m(L-1)$ distinct bits and as many literals, in $L-1$ batches.

\sub{Choosing the branch before the boundary}
At a fresh query admitting either answer, take the child with fewer leaves. The construction keeps local assignments compatible while doing so. With $K$ leaves this spends at most $\log_2 K$ such choices. Now test any sparsely mentioned region. The proof fixes the messages on that branch while leaving a further completion for either choice of final field. Each completion leaves a hard system of the other characteristic.

The growth condition matters. When $m=O(\log(2+N))$, exhaustive verification of each rule has cost $2^{O(m)}$, polynomial in $N$. A single field can finish without exchange.

\foot{\textbf{Volume II}\enspace \bk{237}{Theorem 40.1}, \bk{242}{Lemma 40.3} and \bk{243}{Theorem 40.4}. The \bk{244}{branch argument} proves simultaneity. The lower bound leaves the optimal constant in the volume open.}

\head{observe}{How much does an earlier answer buy?}{10\quad AFFINE RECONSTRUCTION}
Replace the proof task by an observation problem. An unknown $A$ is an affine subspace of $\mathbb F_q^d$ or the empty set. For an affine test $W$ we learn a single bit, whether $W\cap A$ is nonempty. The goal is to identify $A$ exactly. Fix the prime power $q$.

\sub{Finding one new direction at a time}
First test the whole space. If the answer is positive, fix coordinates successively, retaining an intersection at each step, to obtain $a\in A$. Suppose the points found span $a+U$. For each $\ell$ in a basis of the annihilator of $U$, test the hyperplanes
\[
             \ell(x)=\ell(a)+c,\qquad c\in\mathbb F_q^\times.
\]
If all miss, the current span is $A$. A hit lets us find another point outside the span by fixing coordinates inside that hyperplane. At most $d$ enlargements cost $O_q(d^2)$ queries in total. Counting possible middle-dimensional subspaces gives a matching lower bound.

\sub{Why one fixed list costs more}
For a uniformly random affine $k$-space let $Z$ count its points in a fixed test set $W$. Distinct points have nonpositive inclusion covariance, so
\[
             \mathbb E Z=|W|q^{k-d}=\mu_k,\qquad
             \operatorname{Var}Z\le\mu_k.
\]
For small $\mu_k$ the hit probability is at most $\mu_k$. For large $\mu_k$ the miss probability is at most $1/\mu_k$. The answer entropy summed over $k$ is bounded independently of $d$. Each test gives substantial information at only a few dimensions.

\key{If the possible nonempty dimensions form a known nonempty set $J$, the optimal number of tests fixed in advance is
\[
              \Theta_q\!\left(1+\sum_{k\in J}(k+1)(d-k)\right).
\]
All dimensions cost cubic order. A single middle dimension costs quadratic order.}

\foot{\textbf{Volume III}\enspace \bk{331}{Theorem 48.5}. The upper bound for fixed lists is existential. With randomization, \bk{332}{Theorem 48.6} gives two batches, quadratic order and polynomial decoding time with success at least $2/3$ on every target.}

\head{verify}{What changes when the answer is given?}{11\quad OBSERVATION CERTIFICATES}
Suppose a candidate $A$ is supplied. Which truthful intersection answers force the unknown set to equal $A$? Let the possible sets be common zero sets of polynomials of degree at most $r\ge1$ on $\mathbb F_q^d$. Evaluate all reduced monomials of degree at most $r$ at each point $x$, giving a column $v_x$. The allowed sets are exactly the flats
\[
          A=\{x:v_x\in\operatorname{span}\{v_a:a\in A\}\}.
\]
Indeed an equation is a linear functional on these columns. A column outside the span can be separated from it.

\sub{Two independent obligations}
Assume all singleton queries are available. Write $\rho(A)$ for the column rank on $A$. A cover of $A$ is a minimal strictly larger flat. Let $\tau(A)$ be the fewest allowed tests disjoint from $A$ that together meet every cover.
\key{The exact certificate cost is $\rho(A)+\tau(A)$.}
Choose a witness in $A$ for each positive answer. Their closure must be $A$, since a smaller closure would also fit every answer. Negative answers must exclude each cover. Conversely, test the singletons of a column basis, then use an optimal list of negative tests. The positives force containment of $A$, and any proper extension would contain a cover.

\sub{Testing the origin in three dimensions}
Over $\mathbb F_3$, let $r=2$ and allow affine queries. Every pair $\{0,p\}$ with $p\ne0$ is allowed, using $x_i(x_j-p_j)=0$ for all $i,j$. Thus the negative tests must cover all $26$ other points. The six planes $x_i=\pm1$ suffice. Each negative test lies in a plane avoiding zero. Multiplying their defining affine forms gives a function supported exactly at zero, whose reduced polynomial is a scalar multiple of
\[
                     (1-x_1^2)(1-x_2^2)(1-x_3^2).
\]
Its degree forces six planes. The positive singleton brings the cost to seven.

\foot{\textbf{Volume III}\enspace \bk{381}{Theorem 56.1} and \bk{384}{Theorem 56.6}. The \bk{385}{degree argument} counts truthful replies. The additional cost of deriving answers from equations enters in \bk{386}{\S57}.}

\head{character}{When do local tables fit together?}{12\quad CHARACTER EQUATIONS}
Take coordinates in finite Abelian groups and rows $A_jx=b_j$ given by homomorphisms to other finite Abelian groups. Collect them as $Ax=b$. A character $\chi$ of the row-value group is a homomorphism into $\mathbb C^\times$. It yields the equation
\[
             (A^*\chi)(x)=\chi(b),\qquad A^*\chi=\chi\circ A .
\]
Its support consists of coordinates on which the left side depends. An empty support with $\chi(b)\ne1$ proves inconsistency.

\sub{Charging a product before cancellation}
Fix $w$ between the largest row scope and the number of coordinates, with $w\ge1$. Start with the trivial character and all characters of individual rows. Take inverses freely. Multiply two derived characters only if the union of their supports on the left has size at most $w$.
\key{No contradiction is derivable at width $w$ exactly when every scope of at most $w$ coordinates admits a nonempty table satisfying all rows there, with the larger tables projecting onto the smaller ones under every inclusion.}

Here the tables must be chosen simultaneously. Given them, any legal product is valid on the union table and hence on the projection to its remaining support. Conversely, without a contradiction the prescribed values $\chi(b)$ agree for equal left sides. On each scope they define a character of the subgroup of derived left sides. Character extension and finite duality give a realizing point. All such points form the greatest compatible table on that scope.

\sub{Width two sees no problem}
In $\mathbb Z/4$ impose $x-y=0$, $y-z=0$, $z-x=2$. Each pair table projects onto both full coordinates. At width three multiply the equations after applying $t\mapsto i^t$. The left side is $1$ and the right side $-1$. Reduction modulo two would erase the defect.

\foot{\textbf{Volume IV}\enspace \bk{404}{Equation (259)} and \bk{405}{Theorem 59.1}. The greatest tables are cosets even when the competing tables are arbitrary sets. Their existence at width two need not give a global assignment.}

\head{language}{Which primes does a group require?}{13\quad COMPLETE COSET LANGUAGES}
Fix a finite group $G$, possibly non-Abelian. Allow as relations all cosets of subgroups of $G^j$ for $1\le j\le r$. Each variable has one Boolean indicator per value. Require exactly one true indicator and forbid the tuples outside each relation. The question concerns every inconsistent instance in this language.

\key{For a fixed nonempty list $S$ of characteristics, polynomial cost with ordinary clause exchange is possible throughout precisely when $S$ contains
\[
 P_{\rm req}(G,r)=
 \begin{cases}
 \varnothing & r=1,\\
 \{p:\text{a Sylow }p\text{-subgroup of }G\text{ is noncyclic}\}&r=2,\\
 \{p:p\mid |G|\}&r\ge3.
 \end{cases}
\]}
For example, take $G=\mathbb Z/6\times\mathbb Z/15$. The primary factors at $2$ and $5$ are cyclic. At $3$ there are two independent copies of $\mathbb Z/3$. Binary constraints together with unary domains require just characteristic $3$. Ternary constraints raise the required set to $\{2,3,5\}$.

\sub{How a missing prime enters}
For $r\ge3$, restrict each variable to a subgroup of order $p$. Split a bounded-degree flow equation into a chain of partial sums. Each link $u+v=w$ is a ternary subgroup constraint on these domains. A legal tuple at the vertex determines its partial sums. The lower bound must still control publications mentioning those new variables. Section 71 transfers the obstruction using local assignments on vertex stars.

For binary constraints the construction instead uses a noncyclic Sylow subgroup. Both arguments exploit the freedom to restrict domains. If the only permitted relations are binary cosets projecting onto both copies of $G$, with no unary restrictions, the exact set of required primes remains open for general $G$. The positive result for the complete language supplies bounded public width and bounded certificate degree. Thus for this language the lower bounds identify exactly which fields must be available, even when the competing proofs have unrestricted width.

\foot{\textbf{Volume IV}\enspace \bk{511}{Equation (332)}, \bk{513}{Lemma 71.1} and \bk{518}{Corollary 71.7}. The \bk{512}{upper bound} uses the group elimination argument of \S70. It gives no corresponding classification of pure cases.}

\head{dictionary}{Which monomials must a proof retain?}{14\quad SPARSE DICTIONARIES}
A word specifies a partial Boolean assignment by multiplying $x_i$ for ones and $\bar x_i$ for zeros. Multiply words by taking their union, with conflicts giving zero. Retain $1$ for the empty assignment. Keep $x_i+\bar x_i-1$ as a separate equation so a product of complements still costs one word.

\sub{Testing a proposed list}
A dictionary $D$ is a list of words containing $1$. It need not contain the divisors of each entry. In each field start with the span of available input false words, complement equations supported in $D$ and earlier public words. Close this space under multiplication by a literal or a word of $D$ whenever the reduced result lies in $\operatorname{span}D$.

Suppose $xz,yz,x,xy$ are listed but $xyz$ is absent. If $f=xz-yz+x$ is available, the multiplier $xy$ gives
\[
                 (xy)f=xyz-xyz+xy=xy .
\]
Discarding each product outside $D$ before testing cancellation would also admit spurious results. Instead impose zero coefficients on every outside word, then take the inside images of that kernel.

Publish individual words in the resulting space as exclusions of their assignments. Repeat until no field adds a word. Detection means some field obtains $1$.
\key{For an inconsistent input let $M$ be the least detecting dictionary size and $s$ the optimum ordinary flat proof cost. Then
\[
                 M\le1+2s,\qquad s\le C(1+M)^4.
\]}
For the first bound record each monomial and its product with the target's false indicator, reducing both. For the converse, at most $M$ new words are needed. A certificate reuses Boolean reductions for terms sharing a multiplier, keeping its cost cubic in $1+M$.

\foot{\textbf{Volume V}\enspace \bk{661}{Definition 87.1} and \bk{662}{Lemma 87.2 and Theorem 87.3}. For fixed fields one can test a supplied dictionary in polynomial time. \bk{710}{Theorem 91.7} makes existence within a unary budget NP-complete even on contradictory inputs.}

\head{inverse}{Can the input reveal every basis?}{15\quad THE INVERSE PROBLEM}
Fix a finite list $P$ of prime characteristics. Allow unrestricted flat exchange and at most $t\ge1$ dictionary entries. For a candidate $D$ and a hypothetical public set $Z\subseteq D\setminus\{1\}$ let
\[
 E_D(Z)=\{p\in P:\text{field }p\text{ can add a word of }D\setminus Z
                   \text{ given }Z\}.
\]
Compute this set by the linear test on \atp{dictionary}. Even an unreachable $Z$ can certify failure. If $S$ misses $E_D(Z)$, exchanges from the empty set stay inside $Z$ by monotonicity. Conversely, on failure the final public set supplies such a $Z$.

\sub{Combining the alternatives}
A choice $S$ fails at budget $t$ if every candidate dictionary has a blocking set. Select one $Z_D$ per dictionary and form the union
\[
                \bigcup_{D:\,1\in D,\ |D|\le t} E_D(Z_D).
\]
Keep the inclusion-minimal unions as edges. Success means meeting every edge. Thus the complements of the edges are exactly the maximal failures, and the minimal hitting sets give every minimal successful choice.

For example, suppose the retained edges are $\{2,3\}$ and $\{3,5\}$. Using $3$ meets both. Without it we must use both $2$ and $5$. These two bases have different cardinalities and no common method. A singleton edge would force its member into every success.

\sub{A budget we can compute by hand}
For the contradictory units $x,\neg x$, three words suffice. The dictionary $\{1,x,\bar x\}$ contains both input words, whose sum minus the complement equation gives $1$. Any smaller dictionary misses an input word, leaving a satisfiable subsystem. Thus every nonempty field choice succeeds at three and none at two.

\sub{Passing to a sequence}
For contradictions $F_n$ of written lengths $N_n$, polynomial feasibility of a fixed $S$ requires
\[
 \exists a\ge1\quad\forall n\quad\exists D_n\quad
 |D_n|\le(2+N_n)^a\quad\text{and }D_n\text{ detects with }S.
\]
The exponent absorbs constants and finite exceptions. No uniform procedure for choosing the dictionaries follows. A finite test at one size cannot settle the displayed condition.

\foot{\textbf{Volume V}\enspace \bk{912}{Theorem 114.1} gives the finite test and \bk{914}{Theorem 114.3} its family counterpart. The \bk{913}{enumeration for fixed budgets} may have a polynomial exponent depending on $t$.}

\head{boundary}{When can one field do all the work?}{16\quad PRESCRIBED COCHAINS}
Fix a finite Abelian group $A$ of order $a>1$ and $k\ge2$. On a finite oriented simplicial complex assign values to the $(k-1)$-simplices. Each $k$-simplex prescribes the signed sum on its facets. Write $Dx=b$ for these equations and use the direct indicator encoding of length $N$. Suppose the system is inconsistent.

Two features of $b$ matter. Let $P(b)$ be the primes dividing the order of $[b]$ in the quotient of the row-value group by $\operatorname{im}D$. Let $T$ be the least charge for building a character $\lambda$ with
\[
                  \lambda\circ D=1,\qquad \lambda(b)\ne1.
\]
Allow reuse. Each gate costs $a^{|U|}$. Take $U$ to be the row scope at initialization, empty for the trivial character, the boundary support at inversion and the union of both boundary supports at multiplication.

On the oriented boundary of a tetrahedron, prescribe $2$ modulo six on one face and zero elsewhere. Summing the four rows shows $P(b)=\{3\}$, since tripling the target kills it. Combining two pairs of faces first gives a detection of charge
\[
               4\cdot6^3+2\cdot6^5+6^4.
\]
Each pair reads five edges. Its common edge cancels, leaving the same four edges for both pairs.

\sub{A density assumption}
Assume every set $J$ of $(k-1)$-simplices has $|J|\le K|F(J)|$, where $F(J)$ collects their $(k-2)$-faces and $K$ is fixed. For a fixed nonempty PCR list $S$, let $s$ be the individual, case, flat or hybrid optimum.
\key{\[
 \log(2+N+s)=
 \begin{cases}
 \Theta(\log(2+N))& S\cap P(b)\ne\varnothing,\\
 \Theta(\log(2+N+T))& S\cap P(b)=\varnothing.
 \end{cases}
\]}
A matching field detects an inconsistent primary component. Otherwise a change $x\mapsto x+\delta_{k-2}u(x)$ preserves every row since consecutive coboundaries compose to zero. The density bound lets one such change simultaneously shrink the dependence of surviving proof terms. Compatible local tables would then preclude the refutation.

Thus a polynomial hybrid proof here implies a polynomial individual proof. Without the density hypothesis, when the primes miss, the general conversion gives $\log(2+N+T)=O(L+\sqrt{nL})$ for $n$ coordinates and $L=\log(2+N+s)$.

\foot{\textbf{Volume VI}\enspace \bk{940}{Assumptions (638)--(639)}, \bk{941}{Theorem 120.2}, \bk{944}{Lemma 120.3}, \bk{946}{Theorem 120.4} and \bk{1326}{Theorem 225.1}. Here the target is prescribed. Allowing it to vary changes the problem.}

\head{gates}{What does cancellation cost?}{17\quad BINARY CALCULATIONS}
With binary coefficients, detection asks for $z$ with $(D^{\mathsf T}z,b^{\mathsf T}z)=(0,1)$. Consider a related square problem. Given an invertible binary matrix $A$, initialize its columns and add stored vectors to obtain a unit $e_p$. The coefficient vector $A^{-1}e_p$ is fixed. We can still choose the order of addition and reuse intermediate sums.

A column of weight $j$ costs $2^j$. An addition of $u,v$ costs $2^{|\operatorname{supp}u\cup\operatorname{supp}v|}$, once per stored gate. Width is the largest charged scope size.

\sub{Five vertices and a pin}
Take the four edge differences of a path and the value at the first vertex as rows. With $p$ the last row, list the five columns by their supports.
\[
 \{p,a\},\quad \{a,b\},\quad\{b,c\},\quad\{c,d\},\quad\{d\}.
\]
Start at the right. Adding the next column successively leaves the singletons $c,b,a,p$. Each addition costs four.
\key{The least charge is $18+4\cdot4=34$, even with reuse.}
The pin forces the first coefficient to be one. The edge rows propagate it to all five, so the initializations cost at least $18$. Remove unused gates and bypass zero summands. Each remaining addition combines distinct nonzero vectors and costs at least four. With $\ell$ initializations and $r$ additions the connected ancestor graph needs $\ell+r-1$ edges and has at most $2r$. Thus $r\ge4$.

Starting instead with the first and third columns, then adding the second, fourth and fifth, exposes four rows twice. This order costs $18+16+16+8+4=62$. The final vector and even the number of gates have stayed the same.

\sub{An extra column on a pair of edges}
In the paired-edge model one can project away each pair column by summing its two rows. For calculations using each vertex once after unfolding, the optimal width is the larger of the projected tree optimum and the largest original vertex initialization width.

\foot{\textbf{Volume VII}\enspace \bk{1360}{Path and paired-edge hypotheses}, \bk{1361}{four-vertex calculation} and \bk{1362}{Theorem 232.1}. The paired model uses a connected subcubic graph, a pin at degree at most two and disjoint edge pairs giving an invertible matrix.}

\head{mask}{Which rows can be shared across gates?}{18\quad SEARCH FOR A COMMON SET}
Let $A$ be invertible over $\mathbb F_2$, of order $O(t^2)$, with at most three ones per row and column. Join rows touched by a common column. Each gate output, including each initialization, must fit in a common set $Y$ of rows and a connected set of at most $h$ rows that can vary by gate, where $3\le h=O(t)$. The connected set can contain unused rows.

\sub{Testing a supplied set}
Delete $Y$ by projection $\rho$. For each allowed projected vector $u$, keep one attainable lift $a_u$ if possible. Let $K_Y$ consist of attainable vectors supported on $Y$. They form a subspace. Two lifts of $u$ add to a member of $K_Y$, and any such member may be added to a lift.
\[
         \{\text{attainable lifts of }u\}=a_u+K_Y
         \qquad\text{when nonempty}.
\]
Offer each column and then each allowed sum of stored lifts. Record independent differences when an entry already has a lift. Induction on the gates proves these differences span $K_Y$. This tests the target in time $2^{O(t)}$ even for large $Y$. The charge still depends on $|Y|$. Outside it the scope of an addition is at most $3h/2$, since
\[
       2|\operatorname{supp}u\cup\operatorname{supp}v|=|u|+|v|+|u+v|.
\]

\key{On the path of \atp{gates} take $Y=\{p\}$ and $h=3$. The first column has support $\{p,a\}$. Adding the last four columns from right to left gives $\{a\}$. Both lifts project to $\{a\}$. Their difference gives precisely the target $\{p\}$ in the entry over zero.}

\sub{If only the pin is supplied}
Starting with $Y=\{p\}$ permits the pin in every output. Its unit still has to be derived. Remove $p$ and rows $i$ for which $e_i+z_i$ is already attainable with $z_i$ supported on the pin. The remaining components contribute independently modulo $K_Y$. To see the decomposition, express the target in the column basis and apply the stored corrections to remove the deleted rows outside $Y$. Each corrected column meets at most one remaining component, since its original support was a clique. If $e_p$ is still missing, this quotient on the pin has dimension one. Exactly one component matters. Any successful enlargement stays successful after discarding extra rows outside that component.

\foot{\textbf{Volumes VII--VIII}\enspace \bk{1496}{Theorem 269.2}, \bk{1611}{component projections} and \bk{1612}{Theorem 308.3 and Corollary 308.4}. For general targets \bk{1613}{Theorem 308.5} also requires a single connected cover of the remaining support outside the enlarged set.}

\head{coverage}{Can one product certify every sum?}{19\quad ADDITIVE BASES}
Fixing variables along a separator can leave independent components, each with a list of possible contributions to a group total. If a component offers two values, subtract the first from both and adjust the target. The choice is now between zero and one increment. With increments $g_1,\ldots,g_n$ in a finite Abelian group $K$, the attainable totals are
\[
             \Sigma=\left\{\sum_{j\in J}g_j:J\subseteq\{1,\ldots,n\}\right\}.
\]
An additive basis has $\Sigma=K$. Equal entries occupy separate positions. No minimality is required.

\sub{Three positions modulo seven}
Take $1,2,4$ in $\mathbb Z/7$. Every residue has a binary expansion using those positions, and the full set gives a second representation of zero. In the group algebra with $X^7=1$,
\[
                (1+X)(1+X^2)(1+X^4)=2+X+\cdots+X^6.
\]
Could weights make the coefficients equal and nonzero? For a product $\prod_j(c_j+d_jX^{g_j})$ over $\mathbb C$, this requires a zero at each of the six nontrivial seventh roots of unity. Each $g_j$ is invertible modulo seven. A nonzero factor can therefore vanish at most once on these roots. Three factors cannot suffice.

Append three copies of $1$. For a primitive seventh root $\omega$, choose factor $j$ to be $1-\omega^{-jg_j}X^{g_j}$ for $1\le j\le6$. These vanish at the six required roots and are nonzero at $1$. The six residues $jg_j$ modulo seven are $1,4,5,4,5,6$. Relative to $1,\ldots,6$ the product at $1$ gains the factor
\[
  \frac{(1-\omega^{-4})(1-\omega^{-5})}{(1-\omega^{-3})(1-\omega^{-2})}=\omega^5 .
\]
Hence the product at $1$ is $7\omega^5$. Interpolation gives $\omega^5(1+X+\cdots+X^6)$ modulo $X^7-1$.

\sub{A universal coverage bound}
For a finite Abelian group $K$ of exponent dividing $M\ge2$, put $C_0=2^{25}$. The union, with multiplicities, of any $C_0M$ generating sets contains an additive basis of length at most
\[
                    (C_0M/\log_2 M+1)\log_2|K|.
\]
The same selected list serves every target. This guarantees coverage. The example above explains why equal weighted counts would require a separate argument.

\foot{\textbf{Volume IX}\enspace \bk{1860}{Separator interpretation}, \bk{1869}{Theorem 382.1} and \bk{1907}{equation (1194)}. Compare the \bk{1859}{five-residue example}. The product condition depends on the coefficient field.}

\head{counts}{How far apart can the tests be?}{20\quad RANDOM ORDERED BASES}
Take $t$ independent uniform ordered bases of the module $K=(\mathbb Z/210)^r$ and concatenate them. The $tr$ labeled positions give $2^{tr}$ subsets. Write $C(x)$ for the number summing to $x$ and $\mu=2^{tr}/210^r$ for their mean over targets.

\sub{Four thresholds on one distribution}
For each fixed positive integer $t$, as $r\to\infty$ each property holds with probability tending to one at or above the stated value and fails with probability tending to one below it.

\begingroup\smalltab\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}Yr@{}}
\toprule
\textbf{Property of the concatenated list}&\textbf{Least $t$}\\\midrule
$\max_x|C(x)/\mu-1|\le e^{-cr}$ for some fixed $c>0$&8\\
Absolute sum over nontrivial Fourier coefficients below one&12\\
One exact weighted product for $K$ in some field&441\\
One exact weighted product for $K$ over $\mathbb C$&1121\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{What the first two tests measure}
For $t\le7$ there are fewer subsets than targets. At $t=8$ the mean already grows exponentially. A simultaneous concentration estimate controls every count even after deletion of a sufficiently small positive fraction of the positions.

Fourier inversion for independent fair subset choices gives the bound
\[
 \max_x|C(x)/\mu-1|
  \ \le\ \sum_{\chi\ne1}\prod_{j=1}^{tr}
                 \left|\frac{1+\chi(g_j)}{2}\right|.
\]
The absolute values discard cancellation between characters. At eight bases this upper bound grows exponentially while the error decays exponentially.

\key{At twelve bases the Fourier test already certifies coverage with high probability. Even 440 bases typically admit no exact product over any field.}
The last two rows impose equality of nonzero weighted counts as on \atp{coverage}. Their lower bounds concern that specific form of certificate. They leave open the cost of an unrestricted proof of coverage on the same inputs.

\foot{\textbf{Volume IX}\enspace \bk{1913}{Corollary 393.2}, \bk{1914}{Theorem 394.1} and \bk{1915}{Corollary 394.2} with its \bk{1916}{integer checks}. For cancellation inside a single weighted product see \bk{1907}{Theorem 391.1}.}

\head{frontier}{How could we find the short proof?}{21\quad OPEN QUESTIONS}
In the four-clause calculation the shared bit is visible in both pairs. The prover can try its two values or publish a consequence. In a larger system a short proof may exist only after the right intermediate objects have been chosen. The cost of checking the result tells us little about the cost of discovering those objects.

\sub{Find the shared rows from the input}
On \atp{mask} a supplied set $Y$ turns a search into a calculation with linear spaces. Now \bk{1664}{Theorem 327.4} starts with the promise that $O(t)$ common rows and connected covers of size $O(t)$ suffice. Neither the set nor a calculation is supplied. In the restricted terminal systems of \bk{1698}{Theorem 339.2}, even the preliminary connected trials can all fail. Can we find a calculation of the target unit within time and charge $2^{O(t)}$?

The output may use a different set from the promised one. This freedom matters. A negative result for recovering a specified hidden choice need not exclude an algorithm that succeeds by another route. \bk{1776}{Theorem 363.2} gives a selection procedure when suitable candidate lists and features are available. Obtaining them from the input remains a separate task.

\sub{Give a short proof for a typical list}
On \atp{counts}, take eight ordered bases over $\mathbb Z/210$. Even though almost all such lists give very uniform counts as the rank grows, the absolute Fourier bound is usually too large. Can a short deterministic proof certify coverage for typical individual lists? For $8\le t\le440$, the \bk{1916}{threshold table} gives exponential cost for the restricted sums in \bk{1910}{(1197)}. Could $e^{o(r)}$ products suffice if each summand chose independent coefficients at every position?

\key{A probability estimate selects a large set of good inputs. A certificate must explain why this particular input belongs to it. An algorithm must also find the explanation within its own budget.}

\sub{What information would make the task easier?}
For the method bases on \atp{inverse}, a finite test can enumerate candidate monomial lists. An efficient test would have to recognize useful lists or rule them all out. Allowing a specified gap between the positive and negative cost thresholds may be a first step.

\foot{\textbf{Research questions}\enspace See \bk{1924}{Problem 397.1}, the \bk{1925}{dictionary question} and the \bk{1926}{product and coverage questions}. Their status here is relative to the monograph.}

\head{atlas}{Where to find the proofs}{22\quad SOURCE GUIDE}
The first column opens the individual volume. The third column links selected results in the \bk{1}{collected edition}. The final column returns to the corresponding discussion here. Result numbers refer to web edition w001. If a link opens at the first page, search the PDF for the result number.

\begingroup\smalltab\renewcommand{\arraystretch}{1.41}
\begin{tabularx}{\linewidth}{@{}lY>{\raggedright\arraybackslash}p{.252\linewidth}>{\raggedright\arraybackslash}p{.129\linewidth}@{}}
\toprule
\textbf{Vol.}&\textbf{Title}&\textbf{Selected results}&\textbf{Survey pp.}\\\midrule
\vol{01}{3}{I}&Method bases and the price of cooperation&\bk{14}{1.2}, \bk{14}{1.3}, \bk{21}{5.1}&\pg{map}{2}--\pg{flatten}{7}\\
\vol{02}{3}{II}&Rounds, public languages and transport&\bk{234}{39.4}, \bk{237}{40.1}, \bk{243}{40.4}&\pg{rounds}{9}--\pg{path}{10}\\
\vol{03}{3}{III}&Observation, reconstruction and certificates&\bk{331}{48.5}, \bk{381}{56.1}, \bk{384}{56.6}&\pg{observe}{11}--\pg{verify}{12}\\
\vol{04}{3}{IV}&Group constraints and algebraic width&\bk{546}{74.8}, \bk{405}{59.1}, \bk{518}{71.7}&\pg{laws}{8}, \pg{character}{13}--\pg{language}{14}\\
\vol{05}{3}{V}&Definitions, proof search and inverse problems&\bk{662}{87.3}, \bk{912}{114.1}, \bk{914}{114.3}&\pg{dictionary}{15}--\pg{inverse}{16}\\
\vol{06}{3}{VI}&Cochains, topology and coupled constraints&\bk{941}{120.2}, \bk{946}{120.4}, \bk{1326}{225.1}&\pg{boundary}{17}\\
\vol{07}{3}{VII}&Sparse calculations and hidden support&\bk{1362}{232.1}, \bk{1496}{269.2}&\pg{gates}{18}--\pg{mask}{19}\\
\vol{08}{3}{VIII}&Search from partial information&\bk{1612}{308.3}, \bk{1698}{339.2}, \bk{1776}{363.2}&\pg{mask}{19}, \pg{frontier}{22}\\
\vol{09}{3}{IX}&Additive bases, products and counting&\bk{1869}{382.1}, \bk{1913}{393.2}, \bk{1914}{394.1}&\pg{coverage}{20}--\pg{frontier}{22}\\
\bottomrule
\end{tabularx}\par\endgroup
\sub{Three comparisons that keep the input fixed}
\textbf{Replace the protocol.} Return to \atp{separate}. When both characteristics are available, the example separates an adaptive tree from a sequence of clauses. The \bk{14}{exchange bound in Theorem 1.2} also requires a linear number of distinct public variables for polynomial cost on this family.

\textbf{Replace the certificate.} The same random list appears in every row of the table on \atp{counts}. Read the thresholds down the table to see how a sufficient certificate for coverage can demand many more bases than the property being certified.

\textbf{Replace discovery by verification.} On \atp{observe} take an affine subspace of middle dimension among targets of all dimensions. If someone supplies a candidate, the question becomes which answers certify that choice. On \atp{verify} the case $r=1$ includes exactly the affine subspaces and the empty set. The positive tests must span the candidate.

\foot{\textbf{Navigation}\enspace The \ov{2}{three-field example} introduces cooperation. The chapter guide indexes the \gd{2}{early proof models} and the \gd{3}{later search questions}. For a map from shorter papers to the book see the \bk{7}{companion-paper list}.}

\head{references}{Related work and references}{23\quad LITERATURE AND SCOPE}
\sub{What changes when methods communicate?}
\textbf{Algebraic proofs.} Polynomial calculus \cite{CEI} represents contradiction by a derivation of $1$. The formal complements in PCR \cite{ABRW} encode each clause as one monomial. Substituting $1-x$ for each $\bar x$ could produce exponentially many terms.

\textbf{Fields.} The same equations can require very different degrees over different fields \cite{BGIP}. The size--degree method \cite{IPS} converts suitable degree lower bounds into size lower bounds under the \bk{15}{PCR conventions used here}.

\textbf{Protocols.} Separate bounds for individual fields leave open the possibility of a short case tree. The lower bound on \atp{separate} allows each leaf to choose its field. Certified exchange still gives a short proof on the same inputs.

\textbf{Proof search.} The hardness of automating polynomial calculus \cite{Search} concerns search time relative to the shortest proof. On \atp{frontier} the promise constrains the rows used by intermediate sums. General hardness does not settle this restricted problem.

\sub{References}
\begingroup\fontsize{10.2}{12.45}\selectfont
\renewcommand{\section}[2]{}
\endgroup
\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT assisted with the exposition, examples, proof sketches, literature checks and \LaTeX{} source. Checks covered the line costs on \atp{four}, the cyclic example on \atp{coverage} and the integer comparisons on \atp{counts}. Longer arguments are outlined with references to \cite{Book}.}
\label{lastpage}
\end{document}